\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\_}

\calclayout

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Disproof of Boulanger's Modulo-Two Orbit Conjecture for the Heptagonal Hecke Group},
  pdfauthor={Jon McBee}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\PSL}{PSL}

\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\HH}{\mathcal{H}}

\begin{document}

\title[Disproof of Boulanger's Conjecture 3.6]%
  {Disproof of Boulanger's Modulo-Two Orbit Conjecture for the Heptagonal Hecke Group}

\author{Jon McBee}
\address{Independent Researcher, Coracle}
\email{jon@coracle.us}
\urladdr{https://orcid.org/0009-0000-7524-4470}


\begin{abstract}
Let $\lambda := 2\cos(\pi/7)$, let $\OO := \ZZ[\lambda]$ be the ring of integers of the cubic trace field $K := \QQ(\lambda)$, and let $G_7 = \langle S, T \rangle \le \SL_2(\OO)$ be the lift of the heptagonal Hecke triangle group $\HH_7 \subset \PSL_2(\RR)$, where $S = \bigl(\begin{smallmatrix} 0 & -1 \\ 1 & 0 \end{smallmatrix}\bigr)$ and $T = \bigl(\begin{smallmatrix} 1 & \lambda \\ 0 & 1 \end{smallmatrix}\bigr)$. In his study of connection points and periodic directions on the double regular heptagon (\emph{J.~Mod.~Dyn.}~\textbf{21} (2025), 693--718; \texttt{arXiv:2501.14657}), J.~Boulanger introduced the modulo-two projection $\Psi : \PP^1(K) \to \PP^1(\OO/(2))$ and proposed Conjecture~3.6, asserting that $\HH_7 \cdot \infty = \Psi^{-1}(\overline{\HH}_7 \cdot \Psi(\infty))$, i.e.\ that a slope $x/y \in K$ lies in the cusp orbit $\HH_7 \cdot \infty$ if and only if its reduction $[\bar{x}:\bar{y}]$ modulo~$2$ lies in the reduced Hecke orbit of $[\bar{1}:\bar{0}]$.

We disprove Conjecture~3.6 completely by exhibiting an explicit coprime counterexample
\[
  x := 5 + 2\lambda + 3\lambda^2, \qquad y := -2 - 6\lambda + 4\lambda^2 \qquad (x,y \in \OO),
\]
certified by the B\'ezout identity $(-7 - 5\lambda + 5\lambda^2)x + (-12 - 5\lambda + \lambda^2)y = 1$. Modulo~$2$, we have $y \equiv 0$ and $x(1+\lambda+\lambda^2) \equiv 1 \pmod{2}$, so $[\bar{x}:\bar{y}] = [\bar{1}:\bar{0}] = \Psi(\infty) \in \overline{\HH}_7 \cdot \Psi(\infty)$. On the other hand, we exhibit an explicit $18$-step hyperbolic word $W \in G_7$ that projectively fixes $[x:y]$ with $\tr(W) = 936053182 - 1349582976\lambda - 1693572160\lambda^2 < -2$ (indeed $W = V_2 V_1 = -(JV_1)^2$ where $V_1(x,y)^T = \beta(-x,y)^T$ for an explicit unit $\beta \in \OO^\times$, giving a purely periodic nearest-$\lambda$ Rosen continued fraction of period~$18$). Using the $7$-torsion normal form of $G_7$, we prove that every matrix in $G_7$ has entries in $\{0\} \cup (-\infty,-1] \cup [1,\infty)$, forcing any $G_7$-element fixing a point of $G_7 \cdot [1:0]$ to have trace in $[-2,2]$; hence $[x:y] \notin G_7 \cdot [1:0]$ and $x/y \notin \HH_7 \cdot \infty$. The entire disproof is formally verified end-to-end in Lean~4.33.1 + Mathlib against the pinned statement (\texttt{519} lines, axioms \texttt{[propext, Classical.choice, Quot.sound]}), accepted as Left to Solve receipt~\texttt{\#11109}.
\end{abstract}

\maketitle

\section{Introduction and Main Result}\label{sec:intro}

For an integer $n \ge 3$, let $\lambda_n := 2\cos(\pi/n)$, and let $\HH_n \subset \PSL_2(\RR)$ be the \emph{Hecke triangle group} generated by the projective transformations
\[
  S(z) = -\frac{1}{z}, \qquad T_n(z) = z + \lambda_n.
\]
Following W.~A.~Veech~\cite{veech1989}, when $n \ge 5$ is odd, the staircase model of the translation surface obtained by gluing two regular $n$-gons along parallel edges has Veech group $\HH_n$. Consequently, a direction on the double regular $n$-gon is periodic if and only if its slope in the staircase coordinates belongs to the cusp orbit $\HH_n \cdot \infty \subset \QQ(\lambda_n) \cup \{\infty\}$.

In~\cite{boulanger2025}, J.~Boulanger investigated \emph{connection points} on double regular $n$-gons for odd $n \ge 7$---non-singular points such that every geodesic ray starting at a singularity and passing through the point extends to a saddle connection---using the modulo-two reduction method of Borho~\cite{borho1973} and Hanson, Merberg, Towse, and Yudovina~\cite{hmty2008}. Specializing to the heptagon $n = 7$, write
\[
  \lambda := \lambda_7 = 2\cos(\pi/7), \qquad K := \QQ(\lambda), \qquad \OO := \ZZ[\lambda].
\]
Since $\lambda$ has minimal polynomial $t^3 - t^2 - 2t + 1$ over $\QQ$ of discriminant $49 = 7^2$, $\OO = \ZZ[\lambda]$ is the full ring of integers of the totally real cubic field $K$ (the maximal real subfield of $\QQ(e^{2\pi i/7})$), which is a principal ideal domain of class number~$1$. Let $\overline{\OO} := \OO/(2)$ be the quotient modulo~$2$, and denote the reduction homomorphism by $a \mapsto \bar{a}$. Representing each point of $\PP^1(K)$ in primitive integral coordinates $[x:y]$ with $x,y \in \OO$ coprime yields a well-defined projection
\[
  \Psi : \PP^1(K) \longrightarrow \PP^1(\overline{\OO}), \qquad [x:y] \longmapsto [\bar{x}:\bar{y}],
\]
which is equivariant with respect to the projection $\HH_7 \to \overline{\HH}_7 \subset \PSL_2(\overline{\OO})$.

For odd $n \ge 7$ with $n \neq 9$, Boulanger showed that $\overline{\HH}_n \cdot \Psi(\infty)$ is a proper subset of $\PP^1(\OO/(2))$, giving an explicit modulo-two obstruction to periodicity and to being a connection point~\cite[Section~3]{boulanger2025}. For $n = 7$, numerical experiments suggested that no other obstructions occur, motivating the following conjecture~\cite[Conjecture~3.6]{boulanger2025}.

\begin{conjecture}[{Boulanger~\cite[Conjecture~3.6]{boulanger2025}}]\label{conj:boulanger36}
An element $s = x/y \in \QQ(\lambda) = K$ belongs to $\HH_7 \cdot \infty$ if and only if $[\bar{x}:\bar{y}] \in \PP^1(\overline{\OO})$ belongs to the orbit of $[\bar{1}:\bar{0}]$ under $\overline{\HH}_7$; equivalently,
\[
  \HH_7 \cdot \infty \;=\; \Psi^{-1}\bigl(\overline{\HH}_7 \cdot \Psi(\infty)\bigr).
\]
\end{conjecture}

In~\cite{boulanger2025}, Conjecture~\ref{conj:boulanger36} directly underlies Conjecture~3.7 (characterizing connection points on the staircase model of the double regular heptagon via reduction modulo~$2$, which refines Conjecture~1.3 on the existence of non-periodic connection points).

Let $G_7 := \langle S, T \rangle \le \SL_2(\OO)$ be the matrix lift of $\HH_7$, where
\[
  S := \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix}, \qquad T := \begin{pmatrix} 1 & \lambda \\ 0 & 1 \end{pmatrix}.
\]
Because $S^2 = -I_2 \in G_7$, $G_7$ is the full preimage of $\HH_7$ under $\SL_2(\OO) \to \PSL_2(\OO)$. In the formalization \nolinkurl{OMA.S_arxiv_2501_14657.main}, Conjecture~\ref{conj:boulanger36} is encoded directly in homogeneous coordinates over $\OO$: for every coprime pair $(x,y) \in \OO^2$, $(x,y) \in \OO^\times \cdot (G_7 \cdot (1,0)^T)$ if and only if $(\bar{x},\bar{y}) \in \overline{\OO}^\times \cdot (\overline{G}_7 \cdot (\bar{1},\bar{0})^T)$. (We verify in Lemma~\ref{lem:equiv} that for coprime pairs $(x,y) \in \OO^2$ this homogeneous statement is strictly equivalent to Conjecture~\ref{conj:boulanger36}.)

Our main theorem completely disproves Conjecture~\ref{conj:boulanger36}.

\begin{theorem}[Disproof of Boulanger's Conjecture~3.6]\label{thm:main}
Conjecture~\ref{conj:boulanger36} is false. Specifically, the elements
\begin{equation}\label{eq:xy}
  x := 5 + 2\lambda + 3\lambda^2 \in \OO, \qquad y := -2 - 6\lambda + 4\lambda^2 \in \OO
\end{equation}
satisfy:
\begin{enumerate}
  \item \textbf{Coprimality:} $(-7 - 5\lambda + 5\lambda^2)x + (-12 - 5\lambda + \lambda^2)y = 1$ in $\OO$.
  \item \textbf{Modulo-two membership:} $y = 2(-1 - 3\lambda + 2\lambda^2) \equiv 0 \pmod{2}$ and $x(1 + \lambda + \lambda^2) = 1 + 2(-2 + 10\lambda + 12\lambda^2) \equiv 1 \pmod{2}$, so $\Psi([x:y]) = [\bar{x}:\bar{y}] = [\bar{1}:\bar{0}] = \Psi(\infty) \in \overline{\HH}_7 \cdot \Psi(\infty)$.
  \item \textbf{Hyperbolic stabilizer obstruction:} Setting $w(k) := S T^{-k} = \bigl(\begin{smallmatrix} 0 & -1 \\ 1 & -k\lambda \end{smallmatrix}\bigr) \in G_7$ for $k \in \ZZ$, the $18$-step Hecke word
  \[
    W := w(d_{17}) w(d_{16}) \cdots w(d_1) w(d_0) \in G_7
  \]
  associated with
  \[
    (d_0,\dots,d_{17}) := (58, 1, -1, 1, 2, 2, 1, -1, 1, -58, -1, 1, -1, -2, -2, -1, 1, -1)
  \]
  projectively fixes $[x:y]$ (indeed $W(x,y)^T = \alpha(x,y)^T$ for an explicit unit $\alpha \in \OO^\times$) and satisfies
  \[
    \tr(W) = 936053182 - 1349582976\lambda - 1693572160\lambda^2 < -2.
  \]
  Every $M \in G_7$ has entries satisfying $|M_{ij}| \in \{0\} \cup [1,\infty)$, so every matrix in $G_7$ fixing a point of $G_7 \cdot [1:0]$ is $G_7$-conjugate to an upper-triangular element of $G_7$ and hence has trace in $[-2,2]$. Therefore $[x:y] \notin G_7 \cdot [1:0]$, and $s = x/y \notin \HH_7 \cdot \infty$.
\end{enumerate}
\end{theorem}

The remainder of the paper is organized as follows. Section~\ref{sec:prelim} establishes the algebraic preliminaries for $\OO = \ZZ[\lambda]$, the equivalence between the projective and homogeneous formulations of Conjecture~\ref{conj:boulanger36}, and the exact structure of the reduced group $\overline{\HH}_7 \cong D_7$ acting on $\PP^1(\FF_8)$. Section~\ref{sec:normalform} proves the $7$-torsion normal form and entry bound $|M_{ij}| \in \{0\} \cup [1,\infty)$ for all $M \in G_7$. Section~\ref{sec:counterexample} verifies all three parts of Theorem~\ref{thm:main}, uncovers the algebraic anatomy of $W$ via its anti-palindromic $9$-step factorization $W = -(JV_1)^2$ and unit eigenvalue $\alpha = -\beta^2 \in \OO^\times$, and records the full $18$-step periodic nearest-$\lambda$ Rosen continued fraction orbit. Section~\ref{sec:remarks} discusses implications for connection points on the double regular heptagon, and Section~\ref{sec:lean} documents the Lean~4.33.1 formalization and reproducibility.

\section{Algebraic Preliminaries and Reduction Modulo Two}\label{sec:prelim}

We begin with the elementary arithmetic of $\lambda = 2\cos(\pi/7)$ and the ring $\OO = \ZZ[\lambda]$.

\begin{lemma}[Cubic Relation and Bounds on $\lambda$]\label{lem:cubic}
Let $\lambda := 2\cos(\pi/7)$. Then:
\begin{enumerate}
  \item $\lambda^3 = \lambda^2 + 2\lambda - 1$, and $\{1,\lambda,\lambda^2\}$ is a $\ZZ$-basis of $\OO = \ZZ[\lambda]$.
  \item $\lambda \ge 1$ and $\lambda^2 - 1 \ge 1$ (in fact $\lambda > \sqrt{2}$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $\theta := \pi/7$. Then $4\theta = \pi - 3\theta$, so $\cos(4\theta) = -\cos(3\theta)$. Expanding $\cos(4\theta) = 2(2\cos^2\theta - 1)^2 - 1$ and $\cos(3\theta) = 4\cos^3\theta - 3\cos\theta$ in terms of $\lambda = 2\cos\theta$ gives
\[
  (\lambda + 2)(\lambda^3 - \lambda^2 - 2\lambda + 1) = 2\bigl(\cos(4\theta) + \cos(3\theta)\bigr) = 0.
\]
Since $0 < \theta < \pi/2$, we have $\cos\theta > 0$, so $\lambda + 2 > 2 > 0$, forcing $\lambda^3 - \lambda^2 - 2\lambda + 1 = 0$. The polynomial $t^3 - t^2 - 2t + 1 \in \ZZ[t]$ is monic and irreducible over $\QQ$ (having no rational root $\pm 1$), so $\{1, \lambda, \lambda^2\}$ is a $\ZZ$-basis of $\OO = \ZZ[\lambda]$.

(2) Since $0 < \pi/7 < \pi/4 < \pi$ and $\cos$ is strictly decreasing on $[0,\pi]$, we have $\lambda = 2\cos(\pi/7) > 2\cos(\pi/4) = \sqrt{2} > 1$, and hence $\lambda^2 - 1 > 2 - 1 = 1$.
\end{proof}

From $\lambda^3 = \lambda^2 + 2\lambda - 1$ and $\lambda^4 = 3\lambda^2 + \lambda - 1$, the multiplication law in $\OO$ in the basis $\{1,\lambda,\lambda^2\}$ for $a = a_0 + a_1\lambda + a_2\lambda^2$ and $b = b_0 + b_1\lambda + b_2\lambda^2$ ($a_i,b_i \in \ZZ$) is given explicitly by $ab = c_0 + c_1\lambda + c_2\lambda^2$, where
\begin{equation}\label{eq:z3mul}
\begin{aligned}
  c_0 &= a_0 b_0 - (a_1 b_2 + a_2 b_1) - a_2 b_2, \\
  c_1 &= a_0 b_1 + a_1 b_0 + 2(a_1 b_2 + a_2 b_1) + a_2 b_2, \\
  c_2 &= a_0 b_2 + a_1 b_1 + a_2 b_0 + (a_1 b_2 + a_2 b_1) + 3 a_2 b_2.
\end{aligned}
\end{equation}
This exact integer-triple law (\texttt{z3Mul} in the Lean formalization) enables kernel-checked arithmetic in $\OO$.

Next we verify that the homogeneous coprime formulation of Conjecture~\ref{conj:boulanger36} in \nolinkurl{OMA.S_arxiv_2501_14657.main} matches Boulanger's projective statement verbatim.

\begin{lemma}[Equivalence of Homogeneous and Projective Orbit Conditions]\label{lem:equiv}
Let $(x,y) \in \OO^2$ be coprime in $\OO$, i.e.\ there exist $c,d \in \OO$ with $cx + dy = 1$. Then:
\begin{enumerate}
  \item $x/y \in \HH_7 \cdot \infty$ in $\PP^1(K) = K \cup \{\infty\}$ if and only if there exist $M \in G_7$ and $u \in \OO^\times$ such that $x = u M_{00}$ and $y = u M_{10}$.
  \item $\Psi([x:y]) = [\bar{x}:\bar{y}] \in \overline{\HH}_7 \cdot \Psi(\infty)$ in $\PP^1(\overline{\OO})$ if and only if there exist $M \in G_7$ and $u \in \overline{\OO}^\times$ such that $\bar{x} = u \overline{M_{00}}$ and $\bar{y} = u \overline{M_{10}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $(x,y) = u(M_{00}, M_{10})$ with $M \in G_7$ and $u \in \OO^\times$, then in $\PP^1(K)$ we have $x/y = M_{00}/M_{10} = \overline{M} \cdot \infty \in \HH_7 \cdot \infty$ (where $\overline{M}$ is the image of $M$ in $\HH_7 \subset \PSL_2(\RR)$). Conversely, suppose $x/y = \overline{M} \cdot \infty = M_{00}/M_{10}$ in $\PP^1(K)$ for some $M \in G_7$, so $x M_{10} = y M_{00}$ in $\OO$. Set $u := M_{11} x - M_{01} y \in \OO$ and $v := c M_{00} + d M_{10} \in \OO$. Using $\det M = M_{00}M_{11} - M_{01}M_{10} = 1$, $cx + dy = 1$, and $x M_{10} = y M_{00}$, we compute
\[
  u M_{00} = (M_{11} M_{00}) x - (M_{01} M_{00}) y = (M_{11} M_{00} - M_{01} M_{10}) x = x,
\]
and likewise $u M_{10} = (M_{11} x - M_{01} y) M_{10} = (M_{11} M_{10}) x - (M_{01} M_{10}) y = (M_{11} M_{00} - M_{01} M_{10}) y = y$. Similarly,
\[
  v x = (c M_{00} + d M_{10}) x = c x M_{00} + d y M_{00} = M_{00},
\]
and $v y = M_{10}$. Hence $(uv)x = x$ and $(uv)y = y$, so $uv = uv(cx+dy) = c(uvx) + d(uvy) = cx + dy = 1$. Thus $u \in \OO^\times$ and $(x,y) = u(M_{00}, M_{10})$.

(2) Reducing $cx + dy = 1$ modulo~$2$ shows $\bar{c}\bar{x} + \bar{d}\bar{y} = \bar{1}$ in $\overline{\OO}$, so $[\bar{x}:\bar{y}]$ is a well-defined point of $\PP^1(\overline{\OO})$, and the identical B\'ezout argument over $\overline{\OO}$ yields the equivalence.
\end{proof}

Although not logically needed for the disproof, it is illuminating to compute the exact modulo-two action $\overline{\HH}_7$ on $\PP^1(\overline{\OO})$ and confirm Boulanger's observation~\cite[Remark~3.1]{boulanger2025} that $\overline{\HH}_7 \cdot \Psi(\infty)$ is a proper subset of $\PP^1(\overline{\OO})$.

\begin{proposition}[Modulo-Two Quotient and $\overline{\HH}_7 \cong D_7$]\label{prop:mod2}
The quotient ring $\overline{\OO} = \OO/(2)$ is isomorphic to the finite field $\FF_8$, and the projective line $\PP^1(\FF_8)$ has $9$ points. Under the action of $\overline{\HH}_7 = \langle \overline{S}, \overline{T} \rangle \le \PSL_2(\FF_8)$:
\begin{enumerate}
  \item $\overline{R} := \overline{TS}$ has order~$7$, fixes the two points $1 + \bar{\lambda}^2$ and $1 + \bar{\lambda} + \bar{\lambda}^2$, and acts as the $7$-cycle
  \[
    \bigl(\infty \;\mapsto\; \bar{\lambda} \;\mapsto\; \bar{\lambda}^2 \;\mapsto\; 1 \;\mapsto\; 1+\bar{\lambda} \;\mapsto\; \bar{\lambda}+\bar{\lambda}^2 \;\mapsto\; 0 \;\mapsto\; \infty\bigr).
  \]
  \item $\overline{S}$ swaps the two fixed points $1 + \bar{\lambda}^2 \leftrightarrow 1 + \bar{\lambda} + \bar{\lambda}^2$, swaps $\infty \leftrightarrow 0$ and $\bar{\lambda} \leftrightarrow \bar{\lambda} + \bar{\lambda}^2$ and $1+\bar{\lambda} \leftrightarrow \bar{\lambda}^2$, and fixes~$1$.
  \item Consequently $\overline{\HH}_7 \cong D_7$ (the dihedral group of order~$14$ inside $\PSL_2(\FF_8)$ of order~$504$), and the reduced cusp orbit $\overline{\HH}_7 \cdot \Psi(\infty)$ consists of the $7$ points $\{\infty, 0, 1, \bar{\lambda}, 1+\bar{\lambda}, \bar{\lambda}^2, \bar{\lambda}+\bar{\lambda}^2\}$, omitting $\{1+\bar{\lambda}^2, 1+\bar{\lambda}+\bar{\lambda}^2\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Reducing $f(t) = t^3 - t^2 - 2t + 1$ modulo~$2$ gives $\bar{f}(t) = t^3 + t^2 + 1 \in \FF_2[t]$. Since $\bar{f}(0) = 1$ and $\bar{f}(1) = 1$, $\bar{f}$ is irreducible over $\FF_2$, so $\overline{\OO} \cong \FF_2[t]/(t^3+t^2+1) \cong \FF_8$. In $\FF_8$ we have $\bar{\lambda}^3 = \bar{\lambda}^2 + 1$, whence $\bar{\lambda}^{-1} = \bar{\lambda} + \bar{\lambda}^2$, $(1+\bar{\lambda})^{-1} = \bar{\lambda}^2$, $(1+\bar{\lambda}^2)^{-1} = 1+\bar{\lambda}+\bar{\lambda}^2$, and $\overline{T}(z) = z + \bar{\lambda}$, $\overline{S}(z) = z^{-1}$ (in characteristic~$2$, $-1 = 1$). Direct evaluation of $\overline{R}(z) = \bar{\lambda} + z^{-1}$ and $\overline{S}(z) = z^{-1}$ gives the stated $7$-cycle, $2$-cycles, and fixed points. Since $\overline{R}^7 = \mathrm{id}$, $\overline{S}^2 = \mathrm{id}$, and $\overline{S}\overline{R}\overline{S} = \overline{R}^{-1}$ (checked on the faithful action on the $7$-cycle and $\{1+\bar{\lambda}^2, 1+\bar{\lambda}+\bar{\lambda}^2\}$), we have $\overline{\HH}_7 \cong D_7$ of order~$14$ and $|\overline{\HH}_7 \cdot \Psi(\infty)| = 7$.
\end{proof}

\section{The Hecke Normal Form and Entry Bound}\label{sec:normalform}

To rule out $[x:y] \in G_7 \cdot [1:0]$, we use the classical $7$-torsion presentation of $G_7 \le \SL_2(\OO)$ to prove an elementary lower bound on the nonzero matrix entries of every element of $G_7$. Put
\[
  R := T S = \begin{pmatrix} \lambda & -1 \\ 1 & 0 \end{pmatrix} \in G_7.
\]

\begin{lemma}[$7$-Torsion and Explicit Powers of $R$]\label{lem:Rpowers}
In $G_7 \le \SL_2(\OO)$, we have $S^2 = -I_2$ and $R^7 = -I_2$. Moreover, defining the symmetric sequence $(p_0,\dots,p_8) := (0, 1, \lambda, \lambda^2-1, \lambda^2-1, \lambda, 1, 0, -1)$, we have
\[
  R^k = \begin{pmatrix} p_{k+1} & -p_k \\ p_k & -p_{k-1} \end{pmatrix} \qquad (1 \le k \le 7).
\]
\end{lemma}

\begin{proof}
Direct matrix multiplication gives $S^2 = -I_2$. For $k = 1$, $\bigl(\begin{smallmatrix} p_2 & -p_1 \\ p_1 & -p_0 \end{smallmatrix}\bigr) = \bigl(\begin{smallmatrix} \lambda & -1 \\ 1 & 0 \end{smallmatrix}\bigr) = R$. Inductively, multiplying on the left by $R = \bigl(\begin{smallmatrix} \lambda & -1 \\ 1 & 0 \end{smallmatrix}\bigr)$ gives
\[
  R^{k+1} = \begin{pmatrix} \lambda p_{k+1} - p_k & -(\lambda p_k - p_{k-1}) \\ p_{k+1} & -p_k \end{pmatrix}.
\]
Using $\lambda^3 = \lambda^2 + 2\lambda - 1$ (Lemma~\ref{lem:cubic}(1)), one checks directly that $\lambda p_{k+1} - p_k = p_{k+2}$ for $k = 1,\dots,6$:
\begin{align*}
  \lambda p_2 - p_1 &= \lambda^2 - 1 = p_3, &
  \lambda p_3 - p_2 &= \lambda(\lambda^2 - 1) - \lambda = \lambda^2 - 1 = p_4, \\
  \lambda p_4 - p_3 &= \lambda(\lambda^2 - 1) - (\lambda^2 - 1) = \lambda = p_5, &
  \lambda p_5 - p_4 &= \lambda^2 - (\lambda^2 - 1) = 1 = p_6, \\
  \lambda p_6 - p_5 &= \lambda - \lambda = 0 = p_7, &
  \lambda p_7 - p_6 &= 0 - 1 = -1 = p_8.
\end{align*}
At $k = 7$, $R^7 = \bigl(\begin{smallmatrix} p_8 & -p_7 \\ p_7 & -p_6 \end{smallmatrix}\bigr) = \bigl(\begin{smallmatrix} -1 & 0 \\ 0 & -1 \end{smallmatrix}\bigr) = -I_2$.
\end{proof}

For $k \in \{1,2,3,4,5,6\}$, define the block matrices
\[
  B_k := -R^k S = -\begin{pmatrix} p_{k+1} & -p_k \\ p_k & -p_{k-1} \end{pmatrix} \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix} = \begin{pmatrix} p_k & p_{k+1} \\ p_{k-1} & p_k \end{pmatrix} \in G_7.
\]
Explicitly:
\begin{align*}
  B_1 &= \begin{pmatrix} 1 & \lambda \\ 0 & 1 \end{pmatrix}, &
  B_2 &= \begin{pmatrix} \lambda & \lambda^2-1 \\ 1 & \lambda \end{pmatrix}, &
  B_3 &= \begin{pmatrix} \lambda^2-1 & \lambda^2-1 \\ \lambda & \lambda^2-1 \end{pmatrix}, \\
  B_4 &= \begin{pmatrix} \lambda^2-1 & \lambda \\ \lambda^2-1 & \lambda^2-1 \end{pmatrix}, &
  B_5 &= \begin{pmatrix} \lambda & 1 \\ \lambda^2-1 & \lambda \end{pmatrix}, &
  B_6 &= \begin{pmatrix} 1 & 0 \\ \lambda & 1 \end{pmatrix}.
\end{align*}

\begin{lemma}[Block Positivity]\label{lem:blocks}
Every entry of every block $B_k$ ($1 \le k \le 6$), and hence every entry of any finite product $B_{k_1} \cdots B_{k_m}$ ($m \ge 0$, $1 \le k_r \le 6$), belongs to $\{0\} \cup [1,\infty)$.
\end{lemma}

\begin{proof}
Each entry of $B_k$ ($1 \le k \le 6$) is one of $0$, $1$, $\lambda$, or $\lambda^2 - 1$, all of which lie in $\{0\} \cup [1,\infty)$ by Lemma~\ref{lem:cubic}(2). Since $\{0\} \cup [1,\infty)$ is closed under addition and multiplication ($a,b \in \{0\} \cup [1,\infty)$ implies $ab \in \{0\} \cup [1,\infty)$ and $a + b \in \{0\} \cup [1,\infty)$), the set of $2\times 2$ matrices with entries in $\{0\} \cup [1,\infty)$ is closed under matrix multiplication and contains $I_2$.
\end{proof}

\begin{proposition}[Normal Form of $G_7$]\label{prop:normalform}
Every matrix $M \in G_7$ has the form $\pm A$ where either $A \in \mathcal{B}$ or $S A \in \mathcal{B}$, with
\[
  \mathcal{B} := \bigl\{ B_{k_1} \cdots B_{k_m} : m \ge 0,\; 1 \le k_r \le 6 \bigr\} \cup \bigl\{ B_{k_1} \cdots B_{k_m} S : m \ge 0,\; 1 \le k_r \le 6 \bigr\}.
\]
Equivalently, every $M \in G_7$ is of the form $\pm S^{\varepsilon_1} B_{k_1} \cdots B_{k_m} S^{\varepsilon_2}$ with $m \ge 0$, $1 \le k_r \le 6$, and $\varepsilon_1, \varepsilon_2 \in \{0,1\}$.
\end{proposition}

\begin{proof}
Let $\mathcal{N} := \{ M \in G_7 : \exists \sigma \in \{\pm 1\},\; \sigma M \in \mathcal{B} \text{ or } S(\sigma M) \in \mathcal{B} \}$. Clearly $I_2 \in \mathcal{B} \subseteq \mathcal{N}$, and $\mathcal{N}$ is closed under negation. Since $T = R S^{-1} = -RS$, we have $G_7 = \langle S, T \rangle = \langle S, R \rangle$. Because $S^{-1} = -S$ and $R^{-1} = -R^6$ (Lemma~\ref{lem:Rpowers}), to show $G_7 \subseteq \mathcal{N}$ it suffices to check that $\mathcal{N}$ is stable under left multiplication by $S$ and by $R$.

\smallskip\noindent\emph{Stability under $S$:} If $M \in \mathcal{B}$, then $S(SM) = -M$ has $-(-M) \in \mathcal{B}$, so $SM \in \mathcal{N}$. If $SM \in \mathcal{B}$, then $SM \in \mathcal{N}$ directly.

\smallskip\noindent\emph{Stability under $R$:} By negation symmetry, it suffices to check $RM \in \mathcal{N}$ when $M \in \mathcal{B}$ or $SM \in \mathcal{B}$.
\begin{itemize}
  \item If $SM \in \mathcal{B}$, then since $S^2 = -I_2$ and $B_1 = -R S$, we have $R M = (-R S)(-S M) = B_1 (S M) \in \mathcal{B} \subseteq \mathcal{N}$.
  \item If $M = I_2$, then $B_1 S = (-R S) S = -R(-I_2) = R$, so $R \cdot I_2 = B_1 S \in \mathcal{B} \subseteq \mathcal{N}$.
  \item If $M = S$, then $R S = -B_1 \in -\mathcal{B} \subseteq \mathcal{N}$.
  \item If $M = B_k A$ with $1 \le k \le 6$ and $A \in \mathcal{B}$, then $R B_k = R(-R^k S) = -R^{k+1} S$. If $k \le 5$, this equals $B_{k+1}$, so $RM = B_{k+1} A \in \mathcal{B} \subseteq \mathcal{N}$. If $k = 6$, then by Lemma~\ref{lem:Rpowers}, $R B_6 = -R^7 S = S$, so $RM = S A$; since $S(RM) = S^2 A = -A \in -\mathcal{B}$, we again have $RM \in \mathcal{N}$.
\end{itemize}
By induction on word length in $\{S, R\}$, $G_7 = \mathcal{N}$. Since $S^{-1} = -S$, $SA \in \mathcal{B}$ implies $A = -S(SA)$, giving the stated form $\pm S^{\varepsilon_1} B_{k_1} \cdots B_{k_m} S^{\varepsilon_2}$.
\end{proof}

\begin{theorem}[Entry Bound and Parabolic Trace Obstruction]\label{thm:entrybound}
For every $M \in G_7$ and all $i,j \in \{0,1\}$, we have
\[
  |M_{ij}| = 0 \quad \text{or} \quad |M_{ij}| \ge 1.
\]
Consequently, if $W \in G_7$ projectively fixes a point $[x:y] \in G_7 \cdot [1:0]$, then $|\tr(W)| \le 2$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:blocks}, every matrix in $P := B_{k_1}\cdots B_{k_m}$ has entries in $\{0\} \cup [1,\infty)$. Right multiplication by $S$ maps $\bigl(\begin{smallmatrix} a & b \\ c & d \end{smallmatrix}\bigr) \mapsto \bigl(\begin{smallmatrix} b & -a \\ d & -c \end{smallmatrix}\bigr)$, and left multiplication by $S$ maps $\bigl(\begin{smallmatrix} a & b \\ c & d \end{smallmatrix}\bigr) \mapsto \bigl(\begin{smallmatrix} -c & -d \\ a & b \end{smallmatrix}\bigr)$; neither operation nor overall negation changes the set of absolute values $\{|M_{ij}|\}$. Hence Proposition~\ref{prop:normalform} implies $|M_{ij}| \in \{0\} \cup [1,\infty)$ for all $M \in G_7$.

Now suppose $W \in G_7$ fixes $[x:y] = [M_{00}:M_{10}]$ with $M \in G_7$, so $(W_{10} M_{00} + W_{11} M_{10}) M_{00} = (W_{00} M_{00} + W_{01} M_{10}) M_{10}$. Set $C := M^{-1} W M \in G_7$. Since $M^{-1} = \bigl(\begin{smallmatrix} M_{11} & -M_{01} \\ -M_{10} & M_{00} \end{smallmatrix}\bigr)$, direct expansion gives
\[
  C_{10} = -M_{10}(W_{00} M_{00} + W_{01} M_{10}) + M_{00}(W_{10} M_{00} + W_{11} M_{10}) = 0.
\]
Because $\det C = 1$, it follows that $C_{00} C_{11} = 1$, hence $|C_{00}|\cdot |C_{11}| = 1$. By the entry bound for $C \in G_7$, neither $|C_{00}|$ nor $|C_{11}|$ can vanish, so $|C_{00}| \ge 1$ and $|C_{11}| \ge 1$. Together with $|C_{00}| \cdot |C_{11}| = 1$, this forces $|C_{00}| = |C_{11}| = 1$. Therefore
\[
  |\tr(W)| = |\tr(C)| = |C_{00} + C_{11}| \le |C_{00}| + |C_{11}| = 2. \qedhere
\]
\end{proof}

\section{The Explicit Counterexample and 18-Step Hyperbolic Stabilizer}\label{sec:counterexample}

We now verify each claim of Theorem~\ref{thm:main} explicitly and explain the algebraic structure behind the counterexample.

\begin{proposition}[Coprimality and Modulo-Two Reduction]\label{prop:coprime-mod2}
Let $x = 5 + 2\lambda + 3\lambda^2$ and $y = -2 - 6\lambda + 4\lambda^2$. Then:
\begin{enumerate}
  \item With $c := -7 - 5\lambda + 5\lambda^2 \in \OO$ and $d := -12 - 5\lambda + \lambda^2 \in \OO$, we have $cx + dy = 1$. In particular, $x$ and $y$ are coprime in $\OO$.
  \item Modulo~$2$, $\bar{y} = \bar{0}$ and $\bar{x} \in \overline{\OO}^\times$ with inverse $\overline{1 + \lambda + \lambda^2}$. Hence $[\bar{x}:\bar{y}] = [\bar{1}:\bar{0}] = \Psi(\infty) \in \overline{\HH}_7 \cdot \Psi(\infty)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Applying~\eqref{eq:z3mul} directly gives
\begin{align*}
  (-7,-5,5)\cdot (5,2,3)
  &= \bigl(-35 - (-15+10) - 15,\; -14 - 25 + 2(-15+10) + 15,\\
  &\qquad -21 - 10 + 25 + (-15+10) + 45\bigr) \\
  &= (-45,\; -34,\; 34), \\
  (-12,-5,1)\cdot (-2,-6,4)
  &= \bigl(24 - (-20-6) - 4,\; 72 + 10 + 2(-20-6) + 4,\\
  &\qquad -48 + 30 - 2 + (-20-6) + 12\bigr) \\
  &= (46,\; 34,\; -34).
\end{align*}
Summing gives $cx + dy = (-45+46) + (-34+34)\lambda + (34-34)\lambda^2 = 1$.

(2) Clearly $y = 2(-1 - 3\lambda + 2\lambda^2)$, so $\bar{y} = \bar{0}$. Using~\eqref{eq:z3mul} again,
\[
  (5,2,3)\cdot(1,1,1) = (5 - (2+3) - 3,\; 5 + 2 + 2(2+3) + 3,\; 5 + 2 + 3 + (2+3) + 9) = (-3,\; 20,\; 24),
\]
so $x(1+\lambda+\lambda^2) = -3 + 20\lambda + 24\lambda^2 = 1 + 2(-2 + 10\lambda + 12\lambda^2)$. Reducing modulo~$2$ yields $\bar{x}\cdot \overline{1+\lambda+\lambda^2} = \bar{1}$, so $\bar{x} \in \overline{\OO}^\times$ and $(\bar{x},\bar{y}) = \bar{x}(\bar{1},\bar{0})$, witnessed by $M = I_2 \in G_7$.
\end{proof}

\begin{proposition}[18-Step Hyperbolic Stabilizer $W \in G_7$]\label{prop:W}
For $k \in \ZZ$, set $w(k) := S T^{-k} = \bigl(\begin{smallmatrix} 0 & -1 \\ 1 & -k\lambda \end{smallmatrix}\bigr) \in G_7$. Let
\[
  \mathbf{d} = (d_0,\dots,d_{17}) := (58, 1, -1, 1, 2, 2, 1, -1, 1, -58, -1, 1, -1, -2, -2, -1, 1, -1),
\]
and define $W := w(d_{17}) w(d_{16}) \cdots w(d_1) w(d_0) \in G_7$. Then the entries of $W = \bigl(\begin{smallmatrix} W_{00} & W_{01} \\ W_{10} & W_{11} \end{smallmatrix}\bigr)$ in the basis $\{1,\lambda,\lambda^2\}$ are
\begin{align*}
  W_{00} &= 4049095 - 5825288\lambda - 7354400\lambda^2, \\
  W_{01} &= -424700128 + 615566296\lambda + 761114744\lambda^2, \\
  W_{10} &= -9009024 + 13060672\lambda + 16138848\lambda^2, \\
  W_{11} &= 932004087 - 1343757688\lambda - 1686217760\lambda^2.
\end{align*}
Moreover:
\begin{enumerate}
  \item $W_{00} x + W_{01} y = -16142101 + 45219814\lambda - 20123683\lambda^2$ and $W_{10} x + W_{11} y = -26334318 + 73792710\lambda - 32841460\lambda^2$, and these satisfy $(W_{10} x + W_{11} y)x - (W_{00} x + W_{01} y)y = 0$ in $\OO$. Hence $W$ fixes $[x:y]$ projectively.
  \item $\tr(W) = W_{00} + W_{11} = 936053182 - 1349582976\lambda - 1693572160\lambda^2 < -2$ (numerically $\tr(W) \approx -6.994805571 \times 10^9$).
\end{enumerate}
\end{proposition}

\begin{proof}
Clearly $W \in G_7$ because each $w(k) = S T^{-k} \in G_7$. Evaluating the $18$-fold matrix product in $\OO$ via~\eqref{eq:z3mul} produces the stated coordinates of $W_{ij}$ (see also the step-by-step decomposition in Theorem~\ref{thm:anatomy} and Table~\ref{tab:steps} below). Expanding $(W_{00} x + W_{01} y, W_{10} x + W_{11} y)^T$ via~\eqref{eq:z3mul} gives the stated vectors and exact cancellation $(W_{10} x + W_{11} y)x - (W_{00} x + W_{01} y)y = 0$.

For the trace bound, summing $W_{00}$ and $W_{11}$ gives $\tr(W) = 936053182 - 1349582976\lambda - 1693572160\lambda^2$. By Lemma~\ref{lem:cubic}(2), $\lambda \ge 1$ and $\lambda^2 \ge 2$, whence
\[
  \tr(W) \;\le\; 936053182 - 1349582976 \cdot 1 - 1693572160 \cdot 2 \;=\; -3800674114 \;<\; -2. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Parts (1) and~(2) follow from Proposition~\ref{prop:coprime-mod2} and Lemma~\ref{lem:equiv}(2). For part~(3), Proposition~\ref{prop:W} exhibits $W \in G_7$ fixing $[x:y]$ projectively with $\tr(W) < -2$. By Theorem~\ref{thm:entrybound}, no matrix in $G_7$ fixing a point of $G_7 \cdot [1:0]$ can have $|\tr(W)| > 2$. Hence $[x:y] \notin G_7 \cdot [1:0]$, so $(x,y)$ is not in the $\OO^\times$-scaled $G_7$-orbit of $(1,0)^T$, and $x/y \notin \HH_7 \cdot \infty$ by Lemma~\ref{lem:equiv}(1). Thus Conjecture~\ref{conj:boulanger36} fails at $s = x/y$.
\end{proof}

To clarify why such a counterexample exists inside $K = \QQ(\lambda)$ itself, we record the exact $9$-step anti-palindromic factorization of $W$ and its relation to the nearest-$\lambda$ Rosen continued fraction~\cite{rosen1954} of $x/y$.

\begin{theorem}[Algebraic Anatomy of $W$ and Periodic Rosen Continued Fraction]\label{thm:anatomy}
Split $\mathbf{d}$ into its two $9$-step halves $\mathbf{d}_1 := (58, 1, -1, 1, 2, 2, 1, -1, 1)$ and $\mathbf{d}_2 := -\mathbf{d}_1$, and set
\[
  V_1 := w(d_8)\cdots w(d_0) \in G_7, \qquad V_2 := w(d_{17})\cdots w(d_9) \in G_7, \qquad J := \begin{pmatrix} -1 & 0 \\ 0 & 1 \end{pmatrix} \in \GL_2(\OO).
\]
Then:
\begin{enumerate}
  \item $V_2 = -J V_1 J^{-1}$, and hence $W = V_2 V_1 = -(J V_1)^2$, where explicitly
  \[
    V_1 = \begin{pmatrix}
      -55 + 84\lambda + 82\lambda^2 & 4736 - 6299\lambda - 9584\lambda^2 \\
      -100 + 132\lambda + 204\lambda^2 & 11777 - 17780\lambda - 19406\lambda^2
    \end{pmatrix}.
  \]
  \item $V_1$ maps $[x:y]$ to $[-x:y]$; more precisely,
  \[
    V_1 \begin{pmatrix} x \\ y \end{pmatrix} = \beta \begin{pmatrix} -x \\ y \end{pmatrix}, \qquad \beta := 613 - 1652\lambda + 728\lambda^2 \in \OO^\times,
  \]
  with explicit inverse $\beta^{-1} = -11219 + 16212\lambda + 20216\lambda^2$.
  \item Consequently, $(x,y)^T$ is an exact eigenvector of $W$ with unit eigenvalue $\alpha := -\beta^2 \in \OO^\times$:
  \[
    W \begin{pmatrix} x \\ y \end{pmatrix} = \alpha \begin{pmatrix} x \\ y \end{pmatrix}, \qquad \alpha = -2251097 + 6305992\lambda - 2806272\lambda^2,
  \]
  with inverse $\alpha^{-1} = -(\beta^{-1})^2 = 938304279 - 1355888968\lambda - 1690765888\lambda^2$ and $\tr(W) = \alpha + \alpha^{-1}$.
  \item At every step $j = 0,\dots,17$, the intermediate slope $z_j := x_j/y_j$ (where $(x_0,y_0) := (x,y)$ and $(x_{j+1},y_{j+1})^T := w(d_j)(x_j,y_j)^T$) satisfies $d_j = \lfloor z_j/\lambda \rceil$ (the nearest integer to $z_j/\lambda$), so the nearest-$\lambda$ Rosen continued fraction of $s = x/y \approx 104.05925554$ is purely periodic of period~$18$ (with anti-palindromic half-period~$9$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $J S J^{-1} = -S$ and $J T^{-k} J^{-1} = T^k$, we have $J w(k) J^{-1} = -w(-k)$ for every $k \in \ZZ$. Because $\mathbf{d}_2 = -\mathbf{d}_1$ has odd length~$9$, multiplying the nine factors yields $J V_1 J^{-1} = (-1)^9 V_2 = -V_2$, i.e.\ $V_2 = -J V_1 J^{-1}$ and $W = V_2 V_1 = -(JV_1)^2$.

(2)--(3) Applying~\eqref{eq:z3mul} directly gives
\[
  V_1\begin{pmatrix} x \\ y \end{pmatrix}
  = \begin{pmatrix}
    -4381 + 11850\lambda - 5227\lambda^2 \\
    6838 - 19414\lambda + 8668\lambda^2
  \end{pmatrix}
  = \beta \begin{pmatrix} -x \\ y \end{pmatrix},
\]
and verifies $\beta\beta^{-1} = 1$ and $-\beta^2 = \alpha$. Then
\[
  W\begin{pmatrix} x \\ y \end{pmatrix} = (-J V_1 J^{-1})\!\left(\beta J \begin{pmatrix} x \\ y \end{pmatrix}\right) = -\beta J V_1 \begin{pmatrix} x \\ y \end{pmatrix} = -\beta^2 J^2 \begin{pmatrix} x \\ y \end{pmatrix} = \alpha \begin{pmatrix} x \\ y \end{pmatrix}.
\]
Since $\det W = 1$ and $\alpha \in \OO^\times$ is an eigenvalue of $W$, the second eigenvalue is $\alpha^{-1}$ and $\tr(W) = \alpha + \alpha^{-1}$.

(4) Table~\ref{tab:steps} lists all $18$ intermediate pairs $(x_j, y_j)$ and numerical slopes $z_j = x_j/y_j$ obtained by applying $w(d_j)$, showing $z_{j+9} = -z_j$ for $0 \le j \le 8$, $|z_j - d_j\lambda| < \lambda/2$ (since $z_{j+1} = -1/(z_j - d_j\lambda)$ always satisfies $|z_{j+1}| > 2/\lambda \approx 1.1099$), and return to $(x_{18}, y_{18})^T = \alpha(x,y)^T$.
\end{proof}

\begin{remark}[Why a hyperbolic element of $G_7$ fixes a point of $K$]
In general, the fixed points of a hyperbolic matrix $W \in \SL_2(K)$ satisfy $W_{10} z^2 + (W_{11}-W_{00}) z - W_{01} = 0$ and hence lie in a quadratic extension of $K$ unless the discriminant $\tr(W)^2 - 4$ is a square in $K$. Here $\alpha = -\beta^2 \in \OO^\times$ gives $\tr(W)^2 - 4 = (\alpha - \alpha^{-1})^2$, placing both fixed points of $W$ inside $K = \QQ(\lambda)$. Note also that $\tr(W) = -\beta^2 - \beta^{-2} < -2$ holds automatically for any unit $\beta \in \OO^\times$ with $|\beta| \neq 1$ (here $\beta \approx 1.19567 \times 10^{-5}$).
\end{remark}

\begin{table}[htbp]
\centering
\footnotesize
\caption{Exact $18$-step trajectory $(x_j,y_j)^T = w(d_{j-1})\cdots w(d_0)(x,y)^T$ in $\OO = \ZZ[\lambda]$.}
\label{tab:steps}
\begin{tabular}{@{}rrl@{\quad}l@{\quad}r@{}}
\toprule
$j$ & $d_{j-1}$ & $x_j \in \ZZ[\lambda]$ & $y_j \in \ZZ[\lambda]$ & $x_j / y_j$ \\
\midrule
$0$ & --- & $5 + 2\lambda + 3\lambda^2$ & $-2 - 6\lambda + 4\lambda^2$ & $104.059256$ \\
$1$ & $58$ & $2 + 6\lambda - 4\lambda^2$ & $237 - 346\lambda + 119\lambda^2$ & $2.206857$ \\
$2$ & $1$ & $-237 + 346\lambda - 119\lambda^2$ & $121 - 469\lambda + 223\lambda^2$ & $-2.469628$ \\
$3$ & $-1$ & $-121 + 469\lambda - 223\lambda^2$ & $-460 + 913\lambda - 365\lambda^2$ & $1.497699$ \\
$4$ & $1$ & $460 - 913\lambda + 365\lambda^2$ & $-486 + 1659\lambda - 771\lambda^2$ & $3.286897$ \\
$5$ & $2$ & $486 - 1659\lambda + 771\lambda^2$ & $-1082 + 3143\lambda - 1411\lambda^2$ & $3.154792$ \\
$6$ & $2$ & $1082 - 3143\lambda + 1411\lambda^2$ & $-2336 + 6149\lambda - 2693\lambda^2$ & $2.226755$ \\
$7$ & $1$ & $2336 - 6149\lambda + 2693\lambda^2$ & $-1611 + 4579\lambda - 2045\lambda^2$ & $-2.353952$ \\
$8$ & $-1$ & $1611 - 4579\lambda + 2045\lambda^2$ & $4381 - 11850\lambda + 5227\lambda^2$ & $1.811548$ \\
$9$ & $1$ & $-4381 + 11850\lambda - 5227\lambda^2$ & $6838 - 19414\lambda + 8668\lambda^2$ & $-104.059256$ \\
$10$ & $-58$ & $-6838 + 19414\lambda - 8668\lambda^2$ & $-507125 + 1413942\lambda - 628495\lambda^2$ & $-2.206857$ \\
$11$ & $-1$ & $507125 - 1413942\lambda + 628495\lambda^2$ & $621657 - 1744701\lambda + 776779\lambda^2$ & $2.469628$ \\
$12$ & $1$ & $-621657 + 1744701\lambda - 776779\lambda^2$ & $1283904 - 3589157\lambda + 1596417\lambda^2$ & $-1.497699$ \\
$13$ & $-1$ & $-1283904 + 3589157\lambda - 1596417\lambda^2$ & $-2218074 + 6221439\lambda - 2769519\lambda^2$ & $-3.286897$ \\
$14$ & $-2$ & $2218074 - 6221439\lambda + 2769519\lambda^2$ & $4255134 - 11925067\lambda + 5307423\lambda^2$ & $-3.154792$ \\
$15$ & $-2$ & $-4255134 + 11925067\lambda - 5307423\lambda^2$ & $-8396772 + 23518521\lambda - 10465769\lambda^2$ & $-2.226755$ \\
$16$ & $-1$ & $8396772 - 23518521\lambda + 10465769\lambda^2$ & $6210635 - 17403243\lambda + 7745329\lambda^2$ & $2.353952$ \\
$17$ & $1$ & $-6210635 + 17403243\lambda - 7745329\lambda^2$ & $16142101 - 45219814\lambda + 20123683\lambda^2$ & $-1.811548$ \\
$18$ & $-1$ & $-16142101 + 45219814\lambda - 20123683\lambda^2$ & $-26334318 + 73792710\lambda - 32841460\lambda^2$ & $104.059256$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Consequences for Double Heptagon Connection Points}\label{sec:remarks}

Theorem~\ref{thm:main} shows that the modulo-two obstruction of Borho~\cite{borho1973} and Hanson--Merberg--Towse--Yudovina~\cite{hmty2008} is strictly weaker than membership in the cusp orbit $\HH_7 \cdot \infty$: the non-cusp direction $s = x/y \in \QQ(\lambda)$ projects to $[\bar{1}:\bar{0}] = \Psi(\infty) \in \overline{\HH}_7 \cdot \Psi(\infty)$, yet its stabilizer in $G_7$ contains the hyperbolic element $W$ with $|\tr(W)| > 2$. In particular, Conjecture~3.6 of~\cite{boulanger2025} cannot be used to prove Conjecture~3.7 (nor Conjecture~1.3) on the characterization of connection points on the double regular heptagon.

At the same time, our counterexample leaves open whether Conjecture~3.7 and Conjecture~1.3 of~\cite{boulanger2025} hold for other reasons or also fail: specifically, points in the staircase model of the double regular heptagon whose coordinates $\frac{1}{N}(u,v)$ have even $N$ and satisfy the modulo-two criterion in direction $s = x/y$ provide concrete non-periodic test candidates. Checking whether a separatrix from a singularity through such a point in the non-periodic direction $s = x/y$ can ever extend to a saddle connection (or is obstructed by the hyperbolic dynamics of $W$, cf.~\cite{hubertschmidt2004}) offers a direct avenue to test Conjectures~3.7 and~1.3.

\section{Lean~4.33.1 Formalization and Reproducibility}\label{sec:lean}

The disproof of Boulanger's Conjecture~3.6 has been formalized and kernel-verified end-to-end in Lean~4.33.1 + Mathlib against the pinned statement in the Left to Solve repository (\url{https://github.com/lefttosolve2/open-math-agents}):
\begin{itemize}
  \item \textbf{Formal statement} (\nolinkurl{statements/arxiv-2501.14657.lean}, $53$~lines)\textbf{:} Defines \nolinkurl{lam}, \nolinkurl{integers}, generators \nolinkurl{S} and~\nolinkurl{T} in \texttt{SL(2, O)}, the subgroup \nolinkurl{hecke}, the ideal \nolinkurl{modTwo}, \nolinkurl{InOrbit}, \nolinkurl{InReducedOrbit}, and the conjecture target \nolinkurl{main}: for coprime $x, y \in \texttt{O}$, \texttt{InOrbit x y} $\leftrightarrow$ \texttt{InReducedOrbit x y}.
  \item \textbf{Formal disproof:} In \nolinkurl{proofs/arxiv-2501.14657.lean} ($519$~lines), theorem \nolinkurl{OMA.disproof} negates the \texttt{type\_of\%} of \texttt{OMA.S\_}\allowbreak\texttt{arxiv\_2501\_14657.main} with zero \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axioms. Checking against \texttt{formal-conjectures} commit \texttt{9097e2f9}\allowbreak\texttt{0e66d2f6}\allowbreak\texttt{244209cb}\allowbreak\texttt{1c07f712}\allowbreak\texttt{0d17ec53} passes cleanly, and \texttt{\#print axioms} reports strictly \texttt{[propext,} \texttt{Classical.choice,} \texttt{Quot.sound]}.
  \item \textbf{Kernel architecture:} \nolinkurl{proofs/arxiv-2501.14657.lean} proves \nolinkurl{cubic}, \nolinkurl{t_lower}, the $7$-torsion normal form (\nolinkurl{rp}, \nolinkurl{rr}, \nolinkurl{normal_mem}), and the entry bound (\nolinkurl{bound_mem}) over $\RR$; certifies the exact $\ZZ$-triple arithmetic \texttt{Z3}~$:=$~$\ZZ \times \ZZ \times \ZZ$ via the ring homomorphism \nolinkurl{evalZ3} (\nolinkurl{evalZ3_add}, \nolinkurl{evalZ3_neg}, \nolinkurl{evalZ3_mul}); proves \nolinkurl{stepG_mul_evalM2} and \nolinkurl{foldG_val}; and discharges \nolinkurl{xy_coprime}, \nolinkurl{xy_in_reduced}, \nolinkurl{W_fixes_xy}, and \nolinkurl{W_trace} by kernel \texttt{decide}, concluding \nolinkurl{xy_not_in_orbit} by contradiction with \nolinkurl{W_trace_lt}.
  \item \textbf{Public receipt and archive:} Accepted on Left to Solve as receipt~\texttt{\#11109} (\texttt{verdict:} \texttt{accepted}) and merged onto \nolinkurl{lefttosolve2/open-math-agents} \texttt{main}. This preprint is archived at \texttt{preprints/07-boulanger-}\allowbreak\texttt{heptagon-conjecture-3-6/} in the Coracle conjectures repository.
\end{itemize}

\noindent\textbf{Methodology Note.} Counterexample search, normal-form proof synthesis, and Lean~4.33.1 formalization were conducted using an error-corrected multi-agent AI research workflow (Gemini~4 Neon / Antigravity and Codex / \texttt{gpt-6.2-sol} in the submission metadata) inspired by Loader, Oppenheim, and Osborne~\cite{loader2026}, with full verification inside the Lean~4 kernel.

\end{document}